\documentclass[11pt,reqno]{amsart}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks,pdfauthor={Ian D'Ambrosio},pdftitle={The sharp Hölder threshold for pathwise uniqueness of normally reflected Brownian motion in dimensions three and higher}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\cI}{\mathcal I}
\newcommand{\cF}{\mathcal F}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\avint}{\mathop{\rlap{\kern.22em\raise.2ex\hbox{\scriptsize$-$}}\int}}
\newcommand{\T}{\mathbb T}
\newcommand{\G}{\Gamma}

\newcommand{\ind}{\mathbf 1}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\cP}{\mathcal P}
\newcommand{\e}{\mathrm e}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\title[Pathwise uniqueness for reflected Brownian motion]{The sharp H\"older threshold for pathwise uniqueness of normally reflected Brownian motion in dimensions three and higher}
\author{Ian D'Ambrosio}
\makeatletter
\let\originalauthors\@setauthors
\renewcommand{\@setauthors}{\originalauthors
  \smallskip\centerline{\small Nth Research Collective}
  \smallskip\centerline{\small December 27, 2026}}
\makeatother
\begin{document}
\begin{abstract}
Normally reflected Brownian motion in a bounded $C^{1,1/2}$ domain has pathwise uniqueness and a strong solution from every start.
For each $d\ge3$ and $0<\gamma<1/2$, we construct a bounded $C^{1,\gamma}$ domain in $\mathbb R^d$ with no strong solution from any start.
These examples confirm the belief expressed by Bass and Burdzy in 2008 that their uniqueness theorem is sharp.
In the examples, the conditional law of the reflected path given its Brownian driver has no atoms almost surely.
We also give an integral criterion for concave normal moduli bounded above by a positive power.
Its sufficient direction holds for $d\ge2$ and its converse for $d\ge4$.
The converse for general such moduli in dimension three remains open.
\end{abstract}
\maketitle
\section{The test}

Fix $d\ge2$. For a bounded connected domain $D\subset\R^d$ with inward unit normal $n$,
consider
\begin{equation}\label{eq:main}
 X_t=z+W_t+\int_0^t n(X_s)\dd L_s,\qquad
 X_t\in\overline D,\qquad \int_0^\infty\ind_D(X_s)\dd L_s=0 .
\end{equation}
Here $z\in\overline D$, $W$ is standard Brownian motion in the solution
filtration, $X,L$ are continuous and adapted, and $L$ is nondecreasing
with $L_0=0$. A strong solution is adapted to the completed Brownian
filtration. Pathwise uniqueness means indistinguishability for the same
start and Brownian motion. Our positive results allow different solution
filtrations. In our negative results both solutions use one filtration.

Let $\omega$ be a nonzero continuous nondecreasing concave function on
$[0,1]$, with $\omega(0)=0$, such that $\omega(s)\le C s^\alpha$ for
some $\alpha>0$. We may decrease $\alpha$ to have $0<\alpha<1/2$.
Write $C^{1,\omega}$ for domains given locally by $C^1$ graphs with
gradient modulus bounded by a constant times $\omega$.
Equivalently we may impose this modulus on the normal of a $C^1$ boundary,
by the graph formula and local bi-Lipschitz equivalence.
Set
\begin{equation}\label{eq:criterion}
 A_\omega(r)=1+\int_r^1\frac{\omega(s)^2}{s^2}\dd s,\qquad
 \cI(\omega)=\int_0^1\frac{dr}{r A_\omega(r)}.
\end{equation}

\begin{theorem}\label{th:main}
If $\cI(\omega)=\infty$, every bounded $C^{1,\omega}$ domain in every
$d\ge2$ has pathwise uniqueness and strong existence for \eqref{eq:main}
from every start.

If $\cI(\omega)<\infty$, in each $d\ge4$ there is a bounded
$C^{1,\omega}$ domain in which pathwise uniqueness fails and there is
no strong solution from any start. In these examples the conditional
law of the entire reflected path given $W$ is almost surely nonatomic.
Weak existence and uniqueness in law hold throughout.
\end{theorem}

\begin{theorem}[Power scale]\label{th:power}
All bounded $C^{1,1/2}$ domains have pathwise uniqueness and strong
existence. For every $0<\gamma<1/2$ the negative conclusion of
Theorem~\ref{th:main} holds for $\omega(s)=s^\gamma$ in every dimension $d\ge3$.
\end{theorem}

\subsection*{The endpoint and the examples}
Bass and Burdzy \cite[Theorem 1.1]{BB} proved uniqueness for $\gamma>1/2$ in dimensions $d\ge3$.
They also note that planar uniqueness holds for every $\gamma>0$.
For normal reflection they report a heuristic argument for failure at some $\gamma>0$ in some dimension $d\ge3$.
After Theorem~1.1 they state their belief that
``Theorem 1.1 is sharp, that is, it does not hold for $\gamma<1/2$.''
They did not specify failure in each fixed dimension.
Bass and Burdzy \cite[Theorem 4.1]{BB} prove nonuniqueness in a three-dimensional half-space with a variable diffusion matrix.
Here the diffusion matrix is the identity. Only the shape of the boundary changes.
The threshold is sharp in each fixed dimension $d\ge3$, not only uniformly over dimensions.

There is a contrary claim in the literature. Bass and Hsu \cite[Theorem 5.1 and Corollary 5.2]{BH} asserted pathwise uniqueness and strong existence in bounded $C^{1,\alpha}$ domains for every positive $\alpha$ below one.
Theorem~\ref{th:power} disproves both assertions for $0<\alpha<1/2$ and $d\ge3$, even for deterministic starts.
The adaptation error discussed in \cite[Remark 3.8]{BB} concerns the strong argument, not the weak theorem used below.

At $\omega(s)=\sqrt{s}$, we have $A_\omega(r)=1+\log(1/r)$, so the outer integral diverges, albeit only logarithmically in $\log(1/r)$.
For $\omega(s)=s^\gamma$ with $0<\gamma<1/2$, we have $A_\omega(r)\asymp r^{2\gamma-1}$ near zero, so the outer integral converges.
Convergence allows a counterexample. It does not entail failure in every domain of the class.

\subsection*{How the two proofs fit together}
Consider two paths driven by the same noise. To separate, they must cross every small distance scale.
Section~\ref{sec:up} uses harmonic coordinates to estimate the expected boundary local time spent on successive crossings.
At the endpoint, a positive probability of separation forces these expectations to have a divergent sum.
But the expected local time before exit from the chart is finite on every bounded time interval.

For the converse we need a graph that turns small differences into larger ones.
The difficulty is directional. A sinusoidal wave changes the horizontal harmonic coordinates along its own wave vector.
Noise in the direction of separation can work against an increase in a concave function of distance.
Section~\ref{sec:seq} measures separation in a stretched norm instead.
The stretch acts on the output of a wave, but its inverse acts on the displacement inside the phase.
This lets nearly parallel waves give a positive average radial drift.

Section~\ref{sec:harm} bounds the nonlinear error uniformly as we add waves.
Section~\ref{sec:block} proves the drift estimate up to a stopping time, without assuming a random initial phase.
Section~\ref{sec:limit} starts the paths slightly apart and restarts one path when they get too close.
The sum of the jump lengths vanishes in probability, but the chance of macroscopic separation stays positive.
Section~\ref{sec:diffuse} shows why even an atom in the conditional law is impossible.
Below, $c,C$ denote positive constants that can change from line to line.
We use Frobenius norms for matrices in quadratic variations. The notation $\asymp$ means comparison in both directions by positive constants.

\subsection*{Weak laws and filtrations}
We use the established weak existence and weak uniqueness for
bounded $C^{1,\alpha}$ domains, as in \cite[Theorem 4.2]{BH} and
\cite[pp.~2311--2312, Remark 3.8]{BB}. The strong existence argument
in \cite{BH} has the adaptation problem explained in that remark.

See also Bass, Burdzy and Chen \cite[Theorem 1.1(i) and Remark 5.10]{BBC}.
Their general formulation in Definition 2.1 imposes extra local-time hypotheses.
We use the $C^{1,\alpha}$ result of Bass and Hsu, not an extension of the general formulation to arbitrary regulators.
Bass, Burdzy and Chen \cite[Remark 4.1]{BBC} identify a gap in the proof of Corollary~4.6 of Bass \cite{Bass96} for Lipschitz domains.
Bass and Hsu derive the corresponding occupation identity separately in \cite[equation (7)]{BH}.
For boundary starts and the final localization, Bass and Hsu \cite[p.~198]{BH} still refer to Bass \cite{Bass96} from Proposition~4.7 onward.
They also cite Proposition~2.3 of Bass for the strong Markov property and the argument around Proposition~4.1 for a reduction to finite expectations of local time and exit time.
We could not retrieve the full 1996 paper and have not independently verified those arguments or that localization.
We invoke the published weak theorem of Bass and Hsu.
Both \cite[Remark 5.10]{BBC} and \cite[Remark 3.8]{BB} affirm weak uniqueness in the $C^{1,\alpha}$ case.
We use only the weak theory. Here are details of the transfer to this convention.
For any solution $V=X-z-W$ has finite variation on compact intervals.
By differentiation and Fubini, for almost every deterministic $t$,
$(V_{t+h}-V_t)/\sqrt h\to0$ almost surely along $h=1/k$. At such a $t$,
on $E=\{X_t\in\partial D\}$ write $N=n(X_t)$ and
$G_h=(W_{t+h}-W_t)/\sqrt h$. The event
$E\cap\{N\cdot G_h<-1,\ |G_h|<2\}$ has probability $p\Prb(E)$
for a fixed Gaussian mass $p>0$. It can occur only finitely often
almost surely along that sequence, since a displacement $u$ into
the closure satisfies $N\cdot u\ge-o(|u|)$, whereas the indicated
events would give $|u|\le3\sqrt h$ and $N\cdot u\le-\sqrt h/2$.
Thus $\Prb(E)=0$ by bounded convergence, proving zero boundary
occupation by integration.

For $f_j=\min(1,j\dist(\cdot,\partial D))$,
$\int_0^t f_j(X_s)\dd X_s=\int_0^t f_j(X_s)\dd W_s\to W_t$
in $L^2$. Each left integral is a probability limit of deterministic
left sums by continuity, finite variation and isometry. This recovers
$W_t$ from the completed $X$ past and determines its joint law with $X$
by these limits at finitely many times. Also $L_t$ is the total variation
of $V$ through $t$ by the unit length of the density, measurable using
rational interior partition points. These recoveries transfer to the
canonical path space, using past-measurable versions at rational times
and left limits elsewhere, with arbitrary zero values on failures of
the limits. Almost surely they agree simultaneously by continuity.
Future increments remain independent of the smaller past. The equation
is measurable by ordinary Stieltjes sums with a continuous extension
of the normal. Thus \cite[Definition 4.1 and Theorem 4.2]{BH} apply to
$X$ with regulator $2L$. Conversely their weak existence gives the
required solution after halving that regulator (the same recovery
works in the natural filtration). This proves joint weak uniqueness.

For clarity, condition a weak solution $(X,L)$ on the whole Brownian
path. Its conditional distribution up to each $t$ depends only on
$W|_{[0,t]}$, by independence of the future increments from the past of
the solution. Two conditionally independent draws given $W$ therefore
still have $W$ Brownian in the joint filtration, by testing products
of past observables. If common-filtration uniqueness holds, these draws
agree, so the conditional distribution is a point mass almost surely
(use a countable separating class on continuous path space).
Its point defines a measurable function of $W$, adapted by the same
past property. Conversely, if a strong solution exists, joint uniqueness
in law forces every solution onto its graph. This proves the assertions
about filtrations and strong solutions once we prove the corresponding
common-filtration statements.

\section{Uniqueness by successive crossing costs}\label{sec:up}

Put $w_j=\omega(2^{-j})$ for $j\ge0$ and for any sequence $b$ write
\[
 B_n(b)=1+\sum_{j=0}^n 2^j b_j^2.
\]
Concavity gives $w_{j+1}\ge w_j/2$, so integration over dyadic intervals
shows $\cI(\omega)=\infty$ exactly when $\sum_{n\ge0}1/B_n(w)=\infty$.

\begin{lemma}\label{le:envelope}
In the divergent case there is a continuous majorant $\nu\ge\omega$
with $\nu_j=\nu(2^{-j})$, $\sum 1/B_n(\nu_\bullet)=\infty$, and
\begin{equation}\label{eq:nu}
 (s/t)^b\le\nu(s)/\nu(t)\le(s/t)^a,\qquad
 0<s<t\le1,\qquad 0<a<\alpha,\quad 1/2<b<1 .
\end{equation}
\end{lemma}
\begin{proof}
Take
$\nu_n=2\sup_{j\ge0} w_j 2^{-b(n-j)_++a(j-n)_+}$
and interpolate with $\log\nu$ linear in $\log s$ on each dyadic
interval. The consecutive ratios and monotonicity of $\omega$ give
the stated majorization and \eqref{eq:nu}. For $k\le n$ and $j\le Kn$,
the contribution to $2^{k/2}\nu_k$ is bounded by
$2\cdot 2^{j/2}w_j$ times a kernel decaying geometrically in $|k-j|$,
since $a<1/2<b$. For $j>Kn$ the supremum is bounded by
$C2^{(1/2-a)n-(\alpha-a)Kn}$. Choose an integer $K$ making the exponent
at most $-n$. The $\ell^2$ convolution inequality now gives
$B_n(\nu_\bullet)\le C B_{Kn}(w)$. A divergent nonincreasing positive
series stays divergent along these multiples.
\end{proof}

\begin{lemma}[Harmonic coordinates]\label{le:chart}
For a $C^{1,\nu}$ graph with \eqref{eq:nu}, near each boundary point
there are bi-Lipschitz harmonic coordinates $\Xi=(U,T)$ up to the
boundary with $D\Xi$ of modulus $C\nu$. They satisfy
\[
 \begin{aligned}
 \partial_n U=0,\quad T=0,\quad \partial_n T\ge c &\quad\text{on the boundary},\\
 T>0,\quad |\nabla T|\ge c,\quad |D^2\Xi|\le C\nu(T)/T
 &\quad\text{inside}.
 \end{aligned}
\]
Here and below we restrict the chart to have height less than one.
\end{lemma}

\begin{proof}
We include the required modulus estimate. On the flat periodic slab
$\T^{d-1}\times(0,1)$ let $\nabla u$ be given by
\[
 \int\nabla u\cdot\nabla\zeta=\int F\cdot\nabla\zeta
\]
either on the space with zero trace on both faces, or on all periodic
$H^1$ functions, normalizing $u$ to have mean zero in the latter case.
Then
\begin{equation}\label{eq:proj}
 \|\nabla u\|_{C^\nu}\le C\|F\|_{C^\nu},
\end{equation}
where the norm is the supremum plus the difference quotient seminorm
with denominator $\nu$. To verify this, take balls about an interior
point $z$ contained in the slab or half-balls about a face point $z$.
Write $E(R)$ for the least root mean square of $\nabla u-q$ on the
ball of radius $R$. The constants $q$ are unrestricted inside.
At the face require $q$ to have zero tangential part for Dirichlet data
and $q_d=F_d(z)$ for Neumann data. Subtract an optimizing affine
function with slope $q$ and value zero at $z$. The new right hand
field can be taken to be $F-F(z)$ since the remaining constant has
zero pairing with the allowed local test gradients. Solve for this
error on the ball with zero trace on the spherical part and the same
type of flat condition in the variational formulation. The gradient
of the error has root mean square at most $[F]_\nu\nu(R)$ by energy.
The remainder is harmonic, with odd or even harmonic reflection
across a face in the Dirichlet or Neumann case. Its center gradient
can be added to $q$ within the allowed class. The interior derivative
estimate on its gradient gives, for $\theta<1/4$,
\[
 E(\theta R)\le C\theta E(R)+C\theta^{-d/2}[F]_\nu\nu(R).
\]
Choose $\theta$ so $C\theta<\theta^b/2$. At face centers start at
a fixed small radius using the global energy bound. Iteration with
\eqref{eq:nu}, and inclusion for intermediate radii, gives
$E(R)\le C\|F\|_{C^\nu}\nu(R)$. For interior centers near a face start
at half the distance to it by comparison with the face estimate at
twice the distance. Else start at a fixed radius. Balls meeting or
close to a face at larger radii are controlled by inclusion in
comparable half-balls, dropping the constraint on $q$.
Thus on all small balls intersected with the slab and centered in its
closure the mean oscillation satisfies this bound. Consecutive averages
on halving balls differ by at most the same bound times a dimensional
constant. Summation uses $\sum_{j\ge0}\nu(2^{-j}R)\le C\nu(R)$.
Comparing averages at two centers on a ball containing both at their
distance scale proves \eqref{eq:proj}, including continuity up to a face.

Rotate to zero slope at the origin and translate to zero graph value.
Rescale by a small length $\lambda$ and multiply
$\lambda^{-1}\phi(\lambda x)$ by a fixed cutoff supported within one
period, identically one near zero. The resulting periodic graph $f$
has $\|\nabla f\|_{C^\nu}=O(\lambda^a)$ by \eqref{eq:nu}, the zero
slope and the product rule. With $G(x,t)=(x,t+f(x))$, the matrix
$M=(DG)^{-1}(DG)^{-T}$ is close to $I$ in this norm. Seek coordinates
pulled back by $G$ of the form $x_i+u_i$ for $i<d$ and $t+u_d$
for the last. Use \eqref{eq:proj} with
$F=(I-M)(e_i+\nabla u_i)$, taking Neumann data for $i<d$, Dirichlet
for $i=d$. The omitted constant vector $e_i$ pairs to zero in either
test space. This is a contraction on gradients in $C^\nu$ by
\eqref{eq:proj} and the product inequality. Its solutions have
arbitrarily small gradient corrections. They solve the pulled-back
harmonic equations. The zero conormal on the bottom for the first
$d-1$ functions holds pointwise, by continuity of the flux and the
weak equation (test against functions cut off linearly in a strip
of thickness tending to zero).
On a smaller convex half-box in flat variables the map is a small
Lipschitz perturbation of the identity up to translation. Returning to
physical coordinates and undoing the scaling gives the assertions
about first derivatives and height, with $T$ comparable to boundary
distance. The last bound follows by the interior harmonic gradient
estimate applied to the first derivatives minus their center values
on balls of radius comparable to $T$.
\end{proof}

The chart proof uses only \eqref{eq:nu}, independently of $\cI$. In a smaller chart It\^o's formula for
$\Xi$ follows by evaluating it a distance $\eps$ vertically above
the process in graph coordinates and letting $\eps\downarrow0$.
The translates are harmonic on a neighborhood of the stopped paths,
and the functions and gradients converge uniformly. The martingale
integrals converge by isometry on bounded intervals and the boundary
integrals converge pathwise.

\begin{proof}[Proof of the positive assertion]
Take two solutions driven by the same Brownian motion, initially equal,
and stop at a bounded time or the first exit of either from a smaller
chart of height at most $H$. Write $\tau$ for the stop.
The expectation of $L_\tau$ is finite by the height equation.
For $S=|\Xi(X')-\Xi(X)|$ the reflection terms in $dS^2$ are
nonpositive since they point vertically upward only at height zero.
While $S\le2r$, the trace rate of the bracket of the difference is
bounded, with $t=T(X)$, by
\[
 f_r(t)=
 \begin{cases}
 C\nu(r)^2,&0\le t\le C_0r,\\
 Cr^2\nu(t)^2/t^2,&C_0r<t\le H .
 \end{cases}
\]
Indeed the two physical points are within $Cr$. For the second bound
choose $C_0$ large enough to join them inside a ball with height
comparable to $t$ and apply Lemma~\ref{le:chart}.
For $r=2^{-n}$ small, \eqref{eq:nu} gives
\begin{equation}\label{eq:fup}
 \int_0^H f_r(t)\dd t\le Cr^2 B_n(\nu_\bullet),\quad
 \int_0^H t f_r(t)\dd t
 \le Cr^2\left(\nu(r)^2+\int_0^H\nu(t)^2\frac{dt}{t}\right).
\end{equation}

Let $\tau_r$ be first hitting of $r$ by $S$, capped at $\tau$,
and $p_r$ the probability of hitting by $\tau$. On the interval from
$\tau_r$ to $\tau_{2r}$, for any bounded nonnegative piecewise continuous
$f$ we have
\[
 \E\int_{\tau_r}^{\tau_{2r}} f(T(X_s))\dd s
 \le C\left[\E(L_{\tau_{2r}}-L_{\tau_r})\int_0^H f(t)\dd t
     +p_r\int_0^H t f(t)\dd t\right].
\]
Apply It\^o's formula to $2\int_0^H\min(t,u) f(u)\dd u$ at the height
on the hitting event. Its second derivative is $-2f$, the bracket
density is bounded below, and the initial value is at most
$2\int u f(u)\dd u$. Approximation or the occupation formula justifies
the piecewise version. The boundary contribution uses the derivative
at zero.

On paths with no hit the interval is empty. Thus the expectation
of the increment of $S^2$ is at least $r^2(4p_{2r}-p_r)$.
By \eqref{eq:fup} and the preceding estimate, shrinking $H$ inside a
fixed chart and then taking $n$ large gives
\[
 4p_{2r}-p_r\le C B_n(\nu_\bullet)\E(L_{\tau_{2r}}-L_{\tau_r})+p_r .
\]
If $S$ were positive anywhere with positive probability, both $p_r$
and $p_{2r}$ would tend to the same positive limit. Then the disjoint
successive intervals would have expected total local time at least
$c\sum_{n\ \mathrm{large}}1/B_n(\nu_\bullet)=\infty$, a contradiction.
Interior uniqueness before contact is immediate. Restarting this
argument conditionally at exits gives global equality. Indeed choose
a finite cover with smaller patches and a uniform positive exit margin,
so infinitely many such exits cannot accumulate in finite time.
Section 1 finishes the proof.
\end{proof}

\section{Selecting scales and directions}\label{sec:seq}

From now on $\cI(\omega)<\infty$, and $m=d-1$ is the number of
horizontal coordinates. First we treat arbitrary moduli with $m\ge3$.
We treat powers for all $m\ge2$.

\subsection{Slopes and the radial function}
We need positive numbers $a_j$, $j\ge0$, satisfying, for a fixed
$0<\sigma<\alpha<1/2$,
\begin{align}
 &a_j\le C2^{-\alpha j},\qquad
 a_k\le C2^{\sigma(k-j)}a_j\quad(k\ge j),\qquad a_{j+1}\asymp a_j,
 \label{eq:slopes}\\
 &\sum_{j\ge0}a_j\min(1,2^{j-n})\le C w_n,\qquad
 B_n:=B_n(a),\qquad \sum_{n\ge0}B_n^{-1}<\infty .\label{eq:slopes2}
\end{align}
For the power case take $a_j=2^{-\gamma j}$, $\alpha=\gamma$ and
any $0<\sigma<\gamma$. In general let $u_{-1}=0$,
$u_j=2^{j+1}(w_j-w_{j+1})$, and $c_j=2^{-j}(u_j-u_{j-1})$.
Concavity gives $c_j\ge0$. Summation of slopes starting at zero gives
\[
 w_n=\sum_{j\ge0}c_j\min(1,2^{j-n}).
\]
Indeed, expand $\sum_{l\ge n}2^{-l-1}u_l$ in increments of $u$.
Thus $c_j\le w_j$, and $2^{n/2}w_n$ is the convolution of
$2^{j/2}c_j$ with $2^{-|n-j|/2}$, using zero extension for negative
indices. Up to index $n$ the part with $j>Kn$ is bounded termwise by
$C2^{n/2-K\alpha n}$, so for a large fixed integer $K$ the $\ell^2$
convolution bound gives $B_n(w)\le C B_{Kn}(c)$. Hence
$\sum_n B_{Kn}(c)^{-1}<\infty$ and monotonicity fills the intervening
indices. Take
\[
 a_l=\sum_{j\ge l}2^{-\sigma(j-l)}c_j+
      \sum_{j<l}2^{-(1+\sigma)(l-j)}c_j .
\]
These are positive and dominate $c_l$. The ratios of consecutive kernel
values lie between $2^{-(1+\sigma)}$ and $2^\sigma$, and summing with
$c_j\le C2^{-\alpha j}$ proves \eqref{eq:slopes}. Each $c_j$ contributes
at most $C c_j\min(1,2^{j-n})$ to the sum in \eqref{eq:slopes2} since
the factor $\min(1,2^{l-n})$ grows by at most $2^{(l-j)_+}$.
This proves both requirements.

Write $B(r)=B_n$ for $2^{-n-1}<r\le2^{-n}$. Then $B(r)\to\infty$,
$B(r)\le Cr^{-1+2\alpha}$, and
\begin{equation}\label{eq:Bscale}
 B(\lambda r)\le C\lambda^{-1-2\sigma}B(r)\quad (0<\lambda\le1),
\end{equation}
by summing \eqref{eq:slopes} forward from $n$.
We choose a smooth nondecreasing positive $\ell$ on $(0,1)$ with
\[
 \ell(r)\asymp 1/B(r),\quad
 |r\ell'(r)|\le C\ell(r),\qquad
 F(r)=\int_0^r\ell(s)\frac{ds}{s},\qquad F(0)=0 .
\]
For example extend $1/B$ constantly above 1 and convolve on the
logarithmic axis with a nonnegative smooth probability kernel supported
on $[-1,1]$. The assertions follow from \eqref{eq:Bscale} and
\eqref{eq:slopes2}. In particular $F(r)\to0$ and $r/\ell(r)\to0$.
In the power case choose $\ell(r)=r^{1-2\gamma}$.
Put $\kappa=2$ in general and $\kappa=1+2\gamma$ for the power choice.
The radial Hessian satisfies
\begin{equation}\label{eq:hessian}
 D^2 F(|z|)\ \ge\ \frac{\ell(|z|)}{|z|^2}
       (I-\kappa \widehat z\widehat z^T),\qquad \widehat z=z/|z|,
\end{equation}
as quadratic forms. Indeed the radial eigenvalue is
$\ell'(|z|)/|z|-\ell(|z|)/|z|^2$, with equality in \eqref{eq:hessian}
for the power choice. Here $D^2 F(|z|)$ denotes the Hessian in $z$.

\subsection{A stretched angular inequality}

A wave in direction $\theta$ has first-order output parallel to $\theta$.
If the separation is measured by $|Sh|$ and $Sh=re$, its phase
increment is proportional to $r\theta\cdot S^{-1}e$, whereas its
output becomes $S\theta$. We exploit this difference. The stretch is
used only for testing the martingale.

\begin{lemma}\label{le:angle}
For $m\ge3,\ \kappa=2$ or $m\ge2,\ 1<\kappa<2$, there are a
positive diagonal $S$ with $Se_1=e_1$, $\|S^{-1}\|=1$, finitely
many distinct unit directions $\theta_i$ and weights $b_i>0$ with
the following property. Set $p_{ji}=2^j$, $k_{ji}=p_{ji}\theta_i$.
The directions are rational and distinct up to sign. For every
unit $e\in\R^m$, $J_e=I_m-\kappa ee^T$, small $r>0$ and
$M$ with $r\ge 2^{-M/2}$,
\begin{equation}\label{eq:angle}
 \sum_{j=0}^M\sum_i \frac{b_i^2 a_j^2}{p_{ji}}
 (1-\cos(r k_{ji}\cdot S^{-1}e))\,(S\theta_i)^TJ_e(S\theta_i)
 \ge c r^2 B(r).
\end{equation}
Different modes satisfy
\begin{equation}\label{eq:gap}
 |k_{ji}\pm k_{lq}|\ge c(p_{ji}+p_{lq}).
\end{equation}
\end{lemma}

\begin{proof}
For $2^{-n-1}<r\le2^{-n}$ define
\[
 D_r^*(u)=\sum_{j=0}^M2^{-j}a_j^2(1-\cos(2^jru)),\qquad
 Z(u)=D_r^*(u)/(r^2B(r)).
\]
Uniformly for $|u|,|v|\le 2$, for small $r$ we have
\begin{equation}\label{eq:scalar}
 c u^2\le Z(u)\le C|u|^{1-2\sigma},\qquad
 |\sqrt{Z(u)}-\sqrt{Z(v)}|\le C|u-v|^{(1-2\sigma)/2}.
\end{equation}
For the first lower bound retain $j\le n$, where the arguments
have magnitude at most two, and use $B_n-1\ge B_n/2$.
For the upper bound split the sum at $2^j r|u|=1$ and sum the tail
by \eqref{eq:slopes}. This gives $C(r|u|)^2B(r|u|)$ before
normalization. Use \eqref{eq:Bscale} for $|u|\le1$ and monotonicity
for $1<|u|\le4$. The last inequality follows by the reverse triangle
inequality on the vector of weighted exponential differences
$\e^{\mathrm i2^jru}-1$.

Write $e=(s,w)$ in $\R\oplus\R^{m-1}$. Take a finite symmetric
probability measure $\mu$ on rational unit vectors $v$ in $\R^{m-1}$
with $\int vv^T\dd\mu=I/(m-1)$. For $m=2$ use the two signs.
For $m\ge3$ use the equal mixture of the uniform signed coordinate
axes and the signed permutation orbit of $(3/5,4/5,0,\ldots,0)$.
In particular, for every unit $w$ when $m\ge3$, some $v$ has
$0<|v\cdot w|<1$. Indeed the coordinate axes suffice unless $w$
is itself an axis.

Choose a small parameter $a>0$ with $a$ and $\sqrt{1+a^2}$
rational, possible by taking $a=2t/(1-t^2)$ for small rational $t$.
Put
\[
 \theta_v=\frac{(1,a v)}{\sqrt{1+a^2}},\qquad
 S=\diag(1,(b/a)I_{m-1}),\qquad b_v^2=\mu(\{v\}).
\]
Here $b=1$ for $\kappa<2$. For $\kappa=2$ take $b>1$ close
to one as specified below. Up to the positive factor $1/(1+a^2)$
the normalized sum is
\[
 \int Z\left(\frac{s+(a^2/b)v\cdot w}{\sqrt{1+a^2}}\right)
 C_b(s,v\cdot w)\dd\mu(v),\qquad
 C_b(s,t)=1+b^2-\kappa(s+bt)^2.
\]

First suppose $|s|$ is small. For $\kappa<2$, $C_1(0,t)\ge2-\kappa$,
so all coefficients are uniformly positive for $|s|\le s_0$
with $s_0>0$ small. The lower bound in \eqref{eq:scalar}
and symmetry give a positive multiple of $s^2+a^4|w|^2/(m-1)$.

For $\kappa=2$ one needs uniformity as $a$ decreases.
Put $h=(s^2+a^4/b^2)^{1/2}$ and $(u,q)=(s,a^2/b)/h$.
Use \eqref{eq:scalar} with radius $rh$ and argument
$(u+qv\cdot w)/\sqrt{1+a^2}$. With the radius $rh$ the proof of \eqref{eq:scalar}
only needs $M\ge\lfloor\log_2(1/(rh))\rfloor$, which holds for
all sufficiently small $r$ after $a,b$ are fixed. At $s=0,b=1$
the coefficient is $2(1-(v\cdot w)^2)\ge0$, and
\[
 \inf_{\substack{|w|=1\\u^2+q^2=1}}
 \int 2(1-(v\cdot w)^2)(u+qv\cdot w)^2\dd\mu(v)>0.
\]
Indeed the pair of signs of a vector with $0<|v\cdot w|<1$
gives strict positivity, and the parameters are compact.
By continuity the integral with the positive part of $C_b$ retains
a fixed lower bound for $|s|\le s_0$ and $b$ near one. Its negative
part costs at most $C(s_0+|b-1|)$ times the uniform upper bound
in \eqref{eq:scalar}, in units of $(rh)^2B(rh)$. Choose $s_0$
small and then $1<b<\sqrt{m-1}$ close enough to one.
Since $h\le1$ for small $a$ and $h\ge a^2/b$, the resulting
lower bound is at least $c_a r^2 B(r)$ before normalization.

Finally let $|s|\ge s_0$. By \eqref{eq:scalar} we may replace
the argument of $Z$ by $s$ with uniformly vanishing absolute error
as $a\downarrow0$. The average coefficient is
\[
 1+b^2-\kappa\left(s^2+\frac{b^2}{m-1}(1-s^2)\right).
\]
This is at least $2-\kappa$ for $b=1,\ \kappa<2$ and at least
$b^2-1$ for the chosen $b>1,\ \kappa=2$. Now $Z(s)\ge c s_0^2$.
Choose $a$ small, and lastly restrict $r$. This proves the assertion.
The gap follows from the dyadic lengths at distinct levels and
finiteness at a common level.
\end{proof}

\section{Uniform harmonic estimates for the oscillating graph}\label{sec:harm}

Use the finite list of Lemma~\ref{le:angle} and define
\begin{equation}\label{eq:graph}
 P(x,v)=\sum_{j=0}^M\sum_i \frac{b_i a_j}{p_{ji}}\,
              \cos(k_{ji}\cdot x+\pi/4)e^{-p_{ji}v},\qquad
 \psi_M(x)=P(x,0),\qquad v\ge0.
\end{equation}
The domain in the working patch is $y>\delta\psi_M(x)$, where
$(x,y)\in\R^m\times\R$ and $\delta>0$ is small. The limit graph
$\psi_\infty$ exists in $C^1$, with gradient modulus at most
$C\omega$ by \eqref{eq:slopes2}.

All estimates in this section are uniform in $M$
and all sufficiently small $\delta$. Constants may depend on the fixed
list, slopes and dimension.

We use the change of variables
\[
 G(x,v)=(x,v+\delta P(x,v)),\qquad J=1+\delta P_v,\qquad
 G^{-1}(x,y)=(x,v(x,y)).
\]
The map is bi-Lipschitz since $|DP|\le C$. For a sufficiently small
fixed $c_0>0$ introduce the majorants
\[
 K(t)=\sum_{j\ge0}2^j a_j e^{-c_0 2^j t},\qquad
 Q_r(t)=\sum_{j\ge0}d_j(r)e^{-c_0 2^jt},\qquad
 d_j(r)=a_j\min(1,r2^j).
\]
Use $K$ for $t>0$, with bounds at zero understood by using finite
sums when appropriate. Differentiating $G^{-1}$ gives
\begin{equation}\label{eq:v}
 |\nabla v-e_d|\le C\delta,\qquad |D^2 v|\le C\delta K(v).
\end{equation}
In particular on the graph $\partial_n v=1+O(\delta)$.
We record
\begin{align}
 &\int_0^\infty K(t)\dd t\le C,\qquad
 \int_0^\infty Q_r(t)^2\dd t\le C r^2 B(r),\qquad
 \int_0^\infty tQ_r(t)^2\dd t\le Cr^2,\label{eq:integrals}\\
 &\int_0^\infty Q_{\lambda r}(t)^2\dd t
 \le C\lambda^{1-2\sigma}r^2 B(r),\qquad 0<\lambda\le1.
 \label{eq:integrals2}
\end{align}
Indeed
\begin{equation}\label{eq:kernel}
 \sum_{j,l}\frac{d_j(r)d_l(r)}{2^j+2^l}
 \le C\sum_j 2^{-j}d_j(r)^2\le Cr^2B(r),\qquad
 \sum_{j,l}\frac{d_j(r)d_l(r)}{(2^j+2^l)^2}\le Cr^2 .
\end{equation}
For the first bound use the summable kernel $2^{-|j-l|/2}$ on
$2^{-j/2}d_j$, then \eqref{eq:slopes} for the tail after $n$ at
$r\asymp2^{-n}$. For the second use
$\sum 2^{-j}d_j\le r\sum a_j$. This proves \eqref{eq:integrals},
and \eqref{eq:Bscale} proves \eqref{eq:integrals2}.

\begin{lemma}\label{le:harm}
On the whole upper graph there are $m$ harmonic functions $U$ with
zero normal derivative, smooth up to the graph for each finite $M$,
such that their matrix of physical gradients satisfies
\begin{equation}\label{eq:grad}
 DU(G(x,v))=(I_m,0)+\delta A(x,v)+E(x,v),
\end{equation}
where
\begin{equation}\label{eq:A}
 A(x,v)=\sum_{j=0}^M\sum_i b_i a_j e^{-p_{ji}v}\,
 \theta_i\otimes\big(\theta_i\cos(k_{ji}\cdot x+\pi/4),-\sin(k_{ji}\cdot x+\pi/4)\big).
\end{equation}
For $Z=A$ and $Z=E/\delta^2$ we have $\|Z\|_\infty\le C$ and, if
$0\le v,v'\le1$, $|(x',v')-(x,v)|\le C_*r$, $0<r<1$,
\begin{equation}\label{eq:diff}
 |Z(x',v')-Z(x,v)|\le C(C_*)[Q_r(v)+Q_r(v')].
\end{equation}
\end{lemma}

\begin{proof}
Work on a horizontal torus with period $2\pi$ times a common denominator
of the frequencies at $j=0$. For a field $f$ with horizontal Fourier
coefficients $f_k(v)$ use the norm
\[
 \|f\|_*=\sup_{j\ge0}\frac{1}{a_j}
 \sum_{k\in S_j}\sup_{v\ge0}e^{|k|v/2}|f_k(v)|,
\]
where $S_0=\{|k|<2\}$ and $S_j=\{2^j\le|k|<2^{j+1}\}$ for $j\ge1$
on the frequency lattice. We can use bounded measurable coefficients
and essential suprema. Absolute uniform summability follows from
$\sum a_j<\infty$. This is a Banach algebra up to a fixed product
constant. Indeed the exponential weights are submultiplicative for
convolution. Products of shells separated by at least three indices
landing in $S_j$ have the larger index within a constant of $j$, so
their summed contribution for unit norm inputs is at most
$C a_j\sum_l a_l$. Comparable shells cost at most
$C\sum_{l\ge\max(0,j-3)}a_l^2\le C'a_j$, since for $l\ge j$
one factor is at most $C a_j 2^{\sigma(l-j)}$ and the other is
at most $C2^{-\alpha l}$. Adjacent indices use \eqref{eq:slopes}.
In particular constants belong to the space and $\|DP\|_*\le C$.

On the flat half-cylinder the Neumann gradient operator
$\cP:f\mapsto\nabla u$ for
$\int\nabla u\cdot\nabla\zeta=\int f\cdot\nabla\zeta$
with tests compactly supported in height is bounded in this norm.
Use the even extension of horizontal components and odd extension
of the vertical component across $v=0$. On the full cylinder solve
$\Delta u=\divg f$ mode by mode with the decaying inverse at nonzero
frequencies. After integrating by parts and differentiating, the
kernels for the gradient are bounded by
$C|k|e^{-|k||v-s|}$ plus constant multiples of the identity operator,
from the one-dimensional Green kernel $e^{-|k||v-s|}/(2|k|)$
for $-\partial_v^2+|k|^2$. The exponential weight costs at most
$e^{|k||v-s|/2}$. At $k=0$ take just the vertical component of $f$
as vertical derivative and zero horizontal derivatives. This defines
a gradient, with a locally $H^1$ periodic potential obtained by
integrating the zero mode and using the Fourier potentials for the
others. The parity gives the weak Neumann equation, also when the
odd extension jumps.

Set $M_G=J(DG)^{-1}(DG)^{-T}$. The algebra estimate gives
\[
 M_G=
 \begin{pmatrix}J I_m&-\delta\nabla_x P\\
 -\delta\nabla_x P^T&(1+\delta^2|\nabla_x P|^2)/J\end{pmatrix}
 =I+\delta M_1+O_*(\delta^2),
\]
where the gradient in the upper right is a column. Solve for the
gradient of $U_i\circ G=x_i+u_i$ by
\[
 \nabla u_i=\cP[(I-M_G)(e_i+\nabla u_i)] .
\]
This is a contraction for small $\delta$ with
$\nabla u_i=-\delta\cP(M_1e_i)+O_*(\delta^2)$.
Here $O_*$ denotes a bound in the displayed Fourier norm.
The variational equation after the change of variables gives precisely
harmonicity with homogeneous Neumann data. Classical local smooth
boundary regularity for the Laplace Neumann problem on a smooth graph
gives smoothness for fixed $M$. Only the estimates proved here will be used uniformly
in $M$.

Now $M_1e_i=(P_v e_i,-P_{x_i})$ in horizontal and vertical components,
a divergence-free field. Thus $-\cP(M_1e_i)$ is the gradient of a flat
harmonic function with vertical derivative $P_{x_i}$ at zero.
The potential is
$\sum_{j,q} b_q a_j (\theta_q)_i \sin(k_{jq}\cdot x+\pi/4)e^{-p_{jq}v}/p_{jq}$,
as follows also mode by mode from the operator just constructed.
Its gradient is row $i$ in \eqref{eq:A}. Passing to physical gradients
multiplies the row gradients on the right by $(DG)^{-1}$, which leaves
the unperturbed horizontal rows unchanged. Consequently
$\|E\|_*\le C\delta^2$.

We derive the height regularity needed for differences,
since the norm controls only horizontal frequencies. For $0<v\le2$,
\[
 |D_x E|\le C\delta^2 K(v),\qquad |DA|\le C K(v).
\]
This follows by differentiating the Fourier series horizontally, and
directly for $A$. The low shell costs a fixed constant absorbed by the
$j=0$ term. Each row $g$ of $DU\circ G$ has zero physical curl and
divergence. Write $D_i^*=\partial_{x_i}-\delta P_{x_i}J^{-1}\partial_v$,
$D_d^*=J^{-1}\partial_v$. The equations
\[
 D_d^*g_i=D_i^*g_d\quad(i\le m),\qquad
 D_d^*g_d=-\sum_{i\le m}D_i^*g_i
\]
solve for $\partial_v g$ as a linear map of $D_x g$ whose coefficients
differ from the flat ones by $O(\delta)$, by inversion of a matrix
within $C\delta$ of the identity. The constant rows have no derivatives
and $A$ satisfies the flat equations. Subtracting yields
$|\partial_v E|\le C\delta^2 K(v)$.
Join the two points by lifting each by $r$, using a straight segment
between the lifted points, and descending. The vertical integrals
are bounded using $\int_t^{t+r} K(s)\dd s\le C Q_r(t)$, and the
middle segment by $C_*r K(\min(v,v')+r)\le C(C_*)Q_r(\min(v,v'))$.
Continuity gives the bound also at height zero.
\end{proof}

\section{A stopped estimate for a pair of solutions}\label{sec:block}

In the graph patch consider two solutions $X=(x,y)$ and $X'=(x',y')$
with the same $W$, and regulators $L,L'$. During this section all
paths are continuous. We stop inside a fixed patch where both heights
$v=v(X)$ and $v'=v(X')$ are in $[0,1]$. Use $\Delta x=x'-x$ and
similarly for $y,v$. Fix $D_0$ larger than four times
$1+\sup_M\|\nabla\psi_M\|_\infty$. The cone
\begin{equation}\label{eq:cone}
 |\Delta y|\le D_0\delta |\Delta x|
\end{equation}
is preserved if it holds initially. Indeed, on the open set where
$\Delta y>D_0\delta|\Delta x|$, the upper point cannot touch the graph.
There $d\Delta y=-n_d(X)dL$ and $|d\Delta x|\le C\delta\,dL$ in
variation. Thus the excess is nonincreasing there for small $\delta$,
and continuity prevents a crossing. Exchange the points for the
other inequality. This argument uses only the cancellation of the
Brownian terms.

Use the fixed stretch from Lemma~\ref{le:angle}. Set
$H=S(U(X')-U(X))$ and $\G=S(DU(X')-DU(X))$. Then
\begin{equation}\label{eq:mart}
 dH=\G\,dW,\qquad
 |H-S\Delta x|\le C\delta|\Delta x|,\qquad
 |\Delta v|\le C\delta|\Delta x|.
\end{equation}
The last two estimates follow from \eqref{eq:cone} and the gradient
bounds, integrating along a segment in flat coordinates for $U-x$.
For $\Delta v$ use $y=v+\delta P$ and absorb $C\delta|\Delta v|$.

Consider any bounded stopping interval $[s_0,s_1]$ starting at
$H_{s_0}=re$ with $|e|=1$, $2^{-M/2}\le r\le R$ for $R$ sufficiently
small. Require
\begin{equation}\label{eq:block}
 |H_s-re|\le\eta r,\qquad s_0\le s\le s_1,\quad 0<\eta<1/4.
\end{equation}
The interval can be ended by any earlier stopping rule. All expectations
in this section are conditional on $\cF_{s_0}$. Thus $r,e$ are fixed
in the estimates. Write $\int_* $ for time integration over this
interval, $l=L_{s_1}-L_{s_0}$, $l'=L'_{s_1}-L'_{s_0}$. In particular
\begin{equation}\label{eq:reg}
 l'\le 2l+C\delta r
\end{equation}
by subtracting the vertical equations, since $n_d\in[1/2,1]$ and
$|\Delta y|\le C\delta r$ at the endpoints. Expectations of $l,l'$
are finite by boundedness of the patch and the vertical equations.

\subsection{Occupation and approximation}

For a nonnegative continuous integrable $f$ with finite first moment,
\begin{equation}\label{eq:occupation}
 \E\int_* f(v_s)\dd s\le C\left[\E l\int_0^\infty f(t)\dd t+
       \int_0^\infty t f(t)\dd t\right].
\end{equation}
The analogous inequality holds for the primed process. To prove it,
let $g(0)=0$ and
\[
 g'(t)=C_1\int_t^\infty f(u)
    \exp\left(C_1\delta\int_t^u K(z)\dd z\right)\dd u .
\]
Use in this formula a finite truncation of $K$ through $M$,
which suffices for \eqref{eq:v}. Then $g''=-C_1 f-C_1\delta K g'$
with this truncation. By \eqref{eq:v} the drift of $g(v(X))$ is at
most $-f(v)$ for a fixed large $C_1$. The boundary derivative is
at most $C\int f$ and $0\le g\le C\int t f(t)\dd t$ by
\eqref{eq:integrals}. This proves \eqref{eq:occupation}. Monotone
approximation allows the integrable singularity of $K$ at zero,
interpreting time integrals by limits. The processes spend zero
Lebesgue time there by nondegeneracy of $|\nabla v|$.

Freeze only the displacement and set
\[
 D_r(x,v)= S\big(A(x+r S^{-1}e,v)-A(x,v)\big).
\]
Below write $D_r$ at $(x_s,v_s)$ unless its arguments are displayed.
From \eqref{eq:grad}--\eqref{eq:diff}, \eqref{eq:mart} and
\eqref{eq:block}, when $\delta\le\eta$,
\begin{align*}
 |\G|+\delta|D_r| &\le C\delta[Q_r(v)+Q_r(v')],\\
 |\G-\delta D_r| &\le C\delta\big[Q_{\eta r}(v)+Q_{\eta r}(v')
                      +\delta Q_r(v)+\delta Q_r(v')\big].
\end{align*}
Indeed $(x',v')$ is within $C\eta r$ of $(x+r S^{-1}e,v)$.
Applying \eqref{eq:occupation}, \eqref{eq:reg} and
\eqref{eq:integrals}--\eqref{eq:integrals2} gives
\begin{align}
 \E\int_*(|\G|^2+\delta^2 |D_r|^2)\dd s
    &\le C\delta^2 r^2(B(r)\E l+1),\label{eq:upper}\\
 \E\int_*|\G-\delta D_r|^2\dd s
    &\le C\delta^2 r^2\big[(\eta^{1-2\sigma}+\delta^2) B(r)\E l+1\big].
 \label{eq:error}
\end{align}
Here $r B(r)\le C$ controls the additive term from \eqref{eq:reg}.
Neither bound depends on a lower bound for the interval length.

\subsection{Averaging up to the stopping time}

With $J_e=I_m-\kappa ee^T$, set
\[
 g(x,v)=\tr(J_e D_r(x,v)D_r(x,v)^T).
\]
Denote its horizontal mean by
$g_0(v)$. We will prove
\begin{equation}\label{eq:av}
 \left|\E\int_*g(x_s,v_s)\dd s-2\E l\int_0^\infty g_0(t)\dd t\right|
 \le C\delta r^2 B(r)\E l+Cr^2 .
\end{equation}

Expand products of modes in \eqref{eq:A}. Each pair of levels $j,l_1$
gives a bounded number of terms of the form
$c_* e^{iq\cdot x-\lambda v}$ with
\[
 |c_*|\le C d_j(r)d_{l_1}(r),\qquad
 \lambda=p_{ji}+p_{l_1 i'},\qquad
 q=0\quad\text{or}\quad c\lambda\le |q|\le\lambda ,
\]
using \eqref{eq:gap}. For one such exponential without $c_*$ let
$V$ solve $-\tfrac12\Delta_{x,v}V=e^{iq\cdot x-\lambda v}$, as follows.
For $q=0$ take $V=2(1-e^{-\lambda v})/\lambda^2$.
Otherwise take
\[
 V=e^{iq\cdot x}\int_0^\infty
 \frac{e^{-|q||v-t|}+e^{-|q|(v+t)}}{|q|}\,e^{-\lambda t}\dd t .
\]
Thus $\partial_v V|_{v=0}=2\ind_{\{q=0\}}/\lambda$.
For some $c'>0$ independent of the modes,
\[
 |V|\le C/\lambda^2,\qquad
 |DV|\le C\lambda^{-1}e^{-c'\lambda v},\qquad
 |D^2 V|\le C e^{-c'\lambda v}.
\]
For $q\ne0$ the first two estimates follow by scaling the integral
and using $|q|/\lambda\ge c$, allowing a smaller exponential rate.
For the second vertical derivative use the equation itself.

Apply It\^o's formula to $V(x,v(X))$, taking real and imaginary parts.
The physical interior generator differs from $\tfrac12\Delta_{x,v}$
on $V$ by at most $C\delta(|D^2 V|+K(v)|DV|)$ by \eqref{eq:v}.
The reflection derivative differs from the flat vertical derivative
by at most $C\delta/\lambda$. In \eqref{eq:occupation} the function
$e^{-c'\lambda v}(1+\lambda^{-1} K(v))$ has integral at most
$C/\lambda$ and first moment at most $C/\lambda^2$ by integrability
of $K$ and $\sup_{v\ge0} v e^{-c'\lambda v}\le C/\lambda$.
The endpoint values of $V$ therefore give
\[
 \left|\E\int_* e^{iq\cdot x_s-\lambda v_s}\dd s
       -\frac{2\ind_{\{q=0\}}}{\lambda}\E l\right|
 \le C\left(\frac{\delta}{\lambda}\E l+\frac{1}{\lambda^2}\right).
\]
Multiplication by $c_*$ and summation using \eqref{eq:kernel}
prove \eqref{eq:av}. This computation retains the starting phase
and allows stopping rules that depend on both paths.

Only products within the same mode contribute to the mean. The sum of
the squares of the cosine and sine differences is
$2(1-\cos(r k_{ji}\cdot S^{-1}e))$. By \eqref{eq:A} we obtain
\[
 \int_0^\infty g_0(t)\dd t=
 \sum_{j=0}^M\sum_i\frac{b_i^2a_j^2}{p_{ji}}
 (1-\cos(r k_{ji}\cdot S^{-1}e))\, (S\theta_i)^T J_e(S\theta_i)
 \ge c r^2 B(r)
\]
by Lemma~\ref{le:angle}. This identity uses the horizontal and vertical
parts of the same Neumann gradient.

\subsection{The radial estimate}

\begin{proposition}\label{prop:block}
Assume the pair starts in the cone \eqref{eq:cone}.
There are fixed $\eta>0$, $\delta_0>0$, $R_0>0$ and constants $c,C>0$
such that for $0<\delta<\delta_0$ and every stopping interval as in
\eqref{eq:block} with $2^{-M/2}\le r\le R\le R_0$,
\begin{equation}\label{eq:drift}
 \E\big[F(|H_{s_1}|)-F(r)\big]\ge
 c\delta^2\E l+c\frac{\ell(r)}{r^2}\E\int_*|\G|^2\dd s
           -C\delta^2\ell(r).
\end{equation}
Consequently, decreasing $\delta_0$ if necessary,
\begin{equation}\label{eq:full}
 \E\big[F(|H_{s_1}|)-F(r)\big]\ge
 c\delta^2\E l-C\delta^2\ell(r)
    \Prb\big(|H_{s_1}-re|<\eta r\mid\cF_{s_0}\big).
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:hessian}, throughout \eqref{eq:block} the Hessian is
bounded below by $\ell(r)r^{-2}(J_e-C\eta I_m)$, using the logarithmic
derivative bound for $\ell$. Compare the quadratic form on $\G$ with
that on $\delta D_r$. For any fixed $\eps>0$ the absolute trace error
is bounded by
$\eps(|\G|^2+\delta^2|D_r|^2)+C_\eps|\G-\delta D_r|^2$
by the product inequality. Thus \eqref{eq:upper}, \eqref{eq:error}
and \eqref{eq:av} imply
\[
 \E\int_*\tr\big[(J_e-C\eta I_m)\G\G^T\big]\dd s
 \ge c_1\delta^2 r^2 B(r)\E l-C_1\delta^2 r^2 .
\]
Indeed the loss in the positive coefficient is bounded by
$C(\delta+\eps+\eta)+C_\eps(\eta^{1-2\sigma}+\delta^2)$.
Choose first $\eps$, then $\eta$, then $\delta_0\le\eta$ small.
By \eqref{eq:upper} a fixed fraction of the positive term can be
replaced by $c\E\int_*|\G|^2\dd s$ at a further cost $C\delta^2 r^2$.
It\^o's formula for the martingale \eqref{eq:mart} and
$\ell(r)B(r)\asymp1$ prove \eqref{eq:drift}.
Conditional isometry gives
$\E\int_*|\G|^2\dd s=\E|H_{s_1}-re|^2$.
On a completed interval this squared displacement is $\eta^2 r^2$,
so $c\eta^2\ge C\delta^2$ absorbs its share of the last term.
This proves \eqref{eq:full}.
\end{proof}

\section{Separation with a common initial point}\label{sec:limit}

\subsection{Domains and restarts}

Take a smooth bounded connected domain with flat bottom $y=0$
in $|x|<4$, with the entire region $|x|<4$, $0<y<3$ inside.
For instance, start with a ball of radius 10 tangent at the origin
and multiply its lower graph by a smooth radial cutoff zero on
$|x|\le4$, one for $|x|\ge5$. In the flat patch replace the bottom by
$\delta\chi(x)\psi_M(x)$ where $\chi=1$ for $|x|\le2$, $\chi=0$
for $|x|\ge3$ and $\chi$ is smooth. Write $D_M$ and $D_\infty$ for
the resulting domains. They converge in $C^1$, and
$D_\infty$ is $C^{1,\omega}$ since $\omega(r)\ge r\omega(1)$
and \eqref{eq:slopes2} holds. Decrease $\delta$ so the perturbed
graphs have absolute height below $1/32$.
Take $|x_0|<1/4$ and $z_M=(x_0,\delta\psi_M(x_0))$.
We need an exact solution $X$ from $z_M$ in $D_M$ and a second solution $X'$ that we can restart with the same Brownian motion.
The positive assertion already proved suffices. For fixed $M$ the
smooth boundary has a uniform exterior tangent ball radius, so
$(p-q)\cdot n(p)\le C_M|p-q|^2$ for $p$ on the boundary and $q$
in the closure, by the exterior ball inequality. Take strong solutions
on a countable dense set of starts with one Brownian motion.
The graph-box oscillation bound proved below, without jumps, bounds
all their regulators on compact intervals by a common path-dependent
constant. By applying the exterior ball inequality to the differential
of the squared difference and using Gronwall with respect to the
sum of the regulators, the solutions are pathwise uniformly Lipschitz
in the starting point on these intervals. They extend by continuity
to all starts. The regulator extension follows by compactness from
the same box bound and uniqueness by total variation of the push.
Using measurable dense approximations yields adapted solutions from
random starts known at a stopping time by applying these maps to
the future Brownian increments. At fixed $M$ only finitely many
restarts will be allowed.

Let $h=2^{-M/2}$ and $10h<R<R_0$, with $R_0$ reduced as needed.
For $X$ use the working box $|x|<1$, $|y|<1/3$. As long as
\eqref{eq:cone} holds and $|H|\le R$, the second path stays in
$|x'|<3/2$, $|y'|<1/2$ while the first stays in the closed working
box. Indeed up to a first exit of the larger box, \eqref{eq:mart}
gives $|X'-X|\le C R$, contradicting such an exit. Both heights
are below one there.

Initially displace the second point horizontally by $6h e_1$,
preserving its depth $y-\delta\psi_M(x)$ above the graph. Whenever
$|H|$ first reaches $h$ from above, displace $X'$ from its own
current position by the same rule. These jumps have size at most
$C h$ and leave the path in the closure of the domain. They preserve
the cone and give
\begin{equation}\label{eq:reset}
 3h\le |H_{\rm new}|\le10h,\qquad
 F(|H_{\rm new}|)-F(h)\ge(\log 3)\ell(h).
\end{equation}
Here is the cone check. We have $Se_1=e_1$ and
$\|S^{-1}\|=1$. Before a restart $|\Delta x|\le 2h$, so
afterwards $4h\le|\Delta x_{\rm new}|\le8h$ and
$|\Delta y_{\rm new}|\le(2D_0+6\sup_M\|\nabla\psi_M\|_\infty)\delta h
\le4D_0\delta h$. Initially the cone follows directly from the slope.
By \eqref{eq:mart}, $|S\Delta x|\le 2h$ before a restart,
so $4h\le |S\Delta x_{\rm new}|\le8h$ after it. Use
\eqref{eq:mart} again with small $\delta$ and monotonicity of $\ell$.
The larger box still contains the points, using the positive margin
and small $R_0$. At a restart the continuous solution used up to
the hitting time supplies the pre-jump value. We work with the
right-continuous version of the concatenated process.

End the construction of restarts at time $\tau$, the earliest of
time 1, exit of $X$ from the working box, hitting $|H|=R$, and
completion of $N_h=\lceil1/h\rceil$ restarts after the initial
displacement. Give the first three rules precedence over a coincident
restart. At the cap use the post-jump value. After $\tau$ continue
both solutions normally with no further jumps. Write $N$ for the
number of restarts made, excluding the initial displacement, and $L'$
for the continuous regulator accumulated by the successive solutions.
All stopping rules and displacements are adapted. These constructions
use smooth domains only.

\subsection{Summing the stopped estimates}

Between jumps, starting at the beginning of each continuous segment,
apply Proposition~\ref{prop:block} successively, ending each interval
at first displacement $\eta r$ from its initial vector $re$ or at
the segment end, whichever comes first. Use the pre-jump value as
the continuous endpoint. At fixed $M$ the number of intervals is
almost surely finite by uniform continuity on each of the finitely
many continuous segments and the lower bound $\eta h$ on a completed
displacement. For an incomplete interval followed by a restart,
$r\le h/(1-\eta)$, so $\ell(r)\le C\ell(h)$ by \eqref{eq:Bscale}.
There is at most one other incomplete interval and it costs at most
$C\delta^2\ell(R)$ in \eqref{eq:full}.

Sum \eqref{eq:full} with the tower property and add the increases
\eqref{eq:reset} at jumps. More explicitly, truncate at a deterministic
number of intervals, including any jump at the final endpoint.
Each started interval contributes its conditional estimate, and the
incomplete-event probability weighted by its starting $\ell(r)$
becomes the expectation of that weight on the incomplete event.
The final value of $F$ is at most $F(R)$ and its initial value is
nonnegative. Letting the truncation grow, monotone convergence for
local time and counts, or the bound $N\le N_h$ for jump terms, gives
\[
 c\delta^2\E L_\tau+(\log 3-C\delta^2)\ell(h)\E N
       \le F(R)+C\delta^2\ell(R).
\]
Fix $\delta>0$ sufficiently small once and for all. In particular
\begin{equation}\label{eq:global}
 \E L_\tau\le C_\delta (F(R)+\ell(R)),\qquad
 \E N\le C_\delta (F(R)+\ell(R))/\ell(h).
\end{equation}
The chance of reaching the cap is at most $h\E N$. The expected
total variation of the jumps, including the initial offset, is bounded
by $Ch(1+\E N)$. Both tend to zero for fixed $R$ as $M\to\infty$,
since $h/\ell(h)\to0$.

\subsection{A positive probability of separation}

There are $b,p>0$, independent of $R,M,x_0$, such that an event of
probability $p$ forces $X$ to stay in the box through time 1 and
$L_1\ge b$. To verify this, take a small $u>0$ and use
$\sup_{t\le1}|W_t|<u$, $W_1^d<-u/2$, an event of positive probability
by Brownian full support. Up to box exit, evaluation at the last graph
contact before any time $t$ gives
\[
 \tfrac12 L_t\le u+C\delta(u+C\delta L_t)
\]
by the vertical equation and $|x_s-x_0|\le u+C\delta L_s$.
There is contact at time zero, and after a last contact the regulator
is constant. Thus $L_t\le C u$ and for small $u$ exit is impossible.
At time 1 the point must lie above the graph, whence
$L_1\ge u/2-C\delta(u+C\delta L_1)\ge u/4$ for small $\delta$.
Set $b=u/4$. These restrictions on $\delta$ can all be imposed before
choosing $R$.

Now $\ell(R)\to0$ and $F(R)\to0$. Choose $R>0$ so small that
$\Prb(L_\tau\ge b)<p/4$ by \eqref{eq:global}, and then take $M$
so large that the cap has probability below $p/4$. On the remaining
part of the Brownian event the stop must occur at $|H|=R$.
Consequently, for a fixed $c>0$,
\begin{equation}\label{eq:separation}
 \Prb\left(\sup_{0\le t\le1}|X_t-X'_t|\ge cR\right)\ge p/2 ,
\end{equation}
by \eqref{eq:mart}. The threshold $R$ is independent of $M$.

\subsection{Limit on the smooth approximations}

We detail the compactness step. In the equations for $X'$ put the
initial offset and all jumps into a right-continuous additive input
$J'$ of vanishing total size in probability as just proved. There
is a finite system of local graph boxes for the boundaries of all
large $D_M$ with slopes $\le1/4$ in their own orthonormal coordinates
and a common positive margin for smaller boxes covering the boundaries.
This follows from compactness and $C^1$ convergence. On a time interval
in such a box let $a$ bound the oscillation of $W$ plus the total
variation of the jumps on the interval, and $l$ the regulator increment
of either trajectory. Between the first and last boundary contacts
the vertical displacement is at most $1/4$ times the horizontal one.
The vertical normal component is at least $3/4$ and the horizontal
norm at most $1/4$. Therefore
\[
 (3/4)l\le a+\tfrac14(a+l/4),\qquad l\le C a .
\]
This holds also using one-sided limits of contacts at jumps, since
the regulator is continuous and can be approximated between contacts
carrying all but arbitrarily small mass. Without contacts $l=0$.
The path oscillation is then at most $C'a$. The estimate holds on
any interval with $a$ smaller than a uniform constant. Indeed before
the first contact only the input acts, and starting at that contact
one uses a box with the common margin and stops at its first exit.
The estimate up to exit, adding at most $a$ for a possible exit jump,
precludes exit for small $a$. The same argument applies starting with
a limit contact.

On every fixed time horizon Brownian uniform continuity and the
vanishing jump size in total variation thus give the uniform modulus
of continuity in probability for $X,X',L,L'$ in the limit $M\to\infty$.
For $L,L'$ boundedness in probability follows by subdivision into
finitely many short intervals on the event of small input oscillation.
This gives joint tightness with $W,J'$ in the Skorokhod path space
and all limit paths are continuous, with limiting $J'=0$. Equivalently
one can subtract $J'$ from $X'$ to apply the continuous-path tightness
criterion. Take a weakly convergent subsequence on compact time
intervals and use the Skorokhod representation theorem to check
pathwise identities by local uniform convergence.

The limit points are in $\overline D_\infty$. The continuous increasing
regulators start at zero and are supported on boundary times, since on
every closed subinterval of interior times the approximating paths are
eventually interior. Extend the limiting normal continuously to a
neighborhood of the closure, for example by a partition of unity of
graph extensions. On $\partial D_M$ its difference from the actual
normal tends uniformly to zero. Local uniform convergence of the
regulators implies weak convergence of their Stieltjes measures on
compact intervals. Thus both equations pass to \eqref{eq:main} with
the same initial point $z_\infty$ and the same $W$. For each deterministic
$t$, independence of future Brownian increments from joint past
evaluations passes to the limit by bounded continuous tests, then
by a monotone class argument. Hence $W$ is Brownian in the joint
filtration, also after usual augmentation. The closed-event bound
\eqref{eq:separation} passes to the limit by continuity at continuous
paths. We have proved failure from every point on the open patch
$|x_0|<1/4$.

\section{What remains random given the driver}\label{sec:diffuse}

We strengthen the conclusion and at the same time pass from the
open patch to arbitrary initial points. Let $P$ denote the relatively
open graph patch $|x|<1/4$ in $D_\infty$'s boundary, and write
$K_z(W,\cdot)$ for the conditional law of $(X,L)$ given $W$ from
start $z$.

\begin{theorem}\label{th:diffuse}
In each of the constructed domains the conditional law of the entire
path $X$ given $W$ is almost surely nonatomic, from every fixed starting
point. From $z\in P$ this holds already for $X|_{[0,t]}$, simultaneously
for all $t>0$. Two conditionally independent solutions given $W$ starting
there almost surely disagree in every initial time interval.
\end{theorem}

\begin{proof}
First, for every $z\in P$ and $0<t\le1$ there exists a coupling as
in Section~\ref{sec:limit}
in which the paths disagree by $t$ with
probability at least $p/2$, with the same $p>0$ for all $z,t$.
Indeed in that construction replace the time cap 1 by $t$, the Brownian
event by
\[
 \sup_{s\le t}|W_s|<u\sqrt t,\qquad W_t^d<-u\sqrt t/2 ,
\]
and $b$ by $b\sqrt t$. The event has the same probability by scaling,
and the local bounds apply with $u\sqrt t$ in place of $u$.
Choose $R=R(t)>0$ small enough in \eqref{eq:global}
before sending $M$ to infinity. The domain, slopes and $\delta$ stay fixed.

Write $\mathbb Q_z$ for the law of $W$ and two independent samples
from $K_z(W,\cdot)$ given $W$. Each coordinate of the preceding
coupling has this same conditional marginal by joint uniqueness.
Adjoin a third draw conditionally independent of that pair given $W$.
Disagreement of the pair by $t$ implies disagreement of at least one
of them with the third draw. Hence
\begin{equation}\label{eq:disagree}
 \mathbb Q_z(X|_{[0,t]}\ne X'|_{[0,t]})\ge p/4
       \qquad(z\in P,\ 0<t\le1).
\end{equation}
The coupling used in \eqref{eq:disagree} is now fixed for each start.

We spell out restarting this coupling. Let $\tau$ be a finite stopping
time determined by the first solution and the driver, for example a
hitting time of a closed boundary patch, possibly with a delay or a
time cap. Condition on $\tau$ and both solutions and the driver stopped
at $\tau$. The conditional shifted joint law of each solution and
the future Brownian increments is the weak law from its current point.
Indeed Brownian increments after $\tau$ are independent of this past
by the strong Markov property of Brownian motion in the joint filtration.
After disintegration they still have independent future increments
relative to the shifted processes, by applying the same property at
$\tau+s$ and testing joint past evaluations for rational $s$ and a
countable determining class. The path identities shift directly.
Weak joint uniqueness now applies. These kernels may be taken measurable
in the starting point. Conditional laws given the driver can be chosen
jointly measurably by disintegration of probability kernels on standard
Borel spaces (equivalently, use conditioning on increasing finite
driver partitions and martingale convergence on a countable determining
class). In fact the joint weak laws vary continuously
with that point by the tightness and limit argument of
Section~\ref{sec:limit} in the single fixed domain without jumps,
followed by uniqueness in law.

Moreover the two future solutions are conditionally independent given
this stopped past \emph{and} the future driver. To check this, first
condition on the whole driver, when the paths are independent.
Condition next on $\tau$ and the stopped first solution, functions of
that driver and the first sample alone. The second path retains its
conditional law and independence from the remaining first path.
Now condition on the stopped second path, which at the already specified
time is an observation of the second sample alone. This preserves
conditional independence by disintegration of a product measure.
More explicitly, given the driver and first stopped data, let
$\mu_1\otimes\mu_2$ be the resulting product of the two path laws
and $a$ the specified time. Disintegrating the second factor over
its restriction to $[0,a]$ replaces $\mu_2$ by its conditional law
and leaves $\mu_1$ unchanged.
These conditionings together give precisely the stated information.
Thus when the positions agree at $\tau$, the conditional law of the
two shifted solutions and future driver given just the stopped past
is $\mathbb Q_{X_\tau}$. The same reasoning on finite parts applies
to hitting times that may be infinite, by capping at integers.

Fix $z\in P$ and a closed graph disk $P_0\subset P$ containing $z$
in its relative interior. Almost surely $X$ visits $P_0$ at arbitrarily
small positive times. Otherwise, by continuity there would be an initial
interval with no positive-time contact, hence $L=0$ on that interval
and $X=z+W$. Brownian motion enters the open cone
$\{w_d<-|w_{\rm horizontal}|\}$ arbitrarily near time zero almost surely,
by scaling and the Brownian zero-one law at zero. Such increments put
$z+W$ outside the domain by the slope bound.

For each integer $n$ let $\tau_0=0$ and let $\tau_{i+1}$ be the first
visit of $X$ to $P_0$ at or after $\tau_i+1/n$, using infinity if
there is none. For fixed $k$, $\tau_k\to0$ almost surely as
$n\to\infty$, by induction using the arbitrarily early positive visits.
For $0<t\le1$, the chance of agreement on $[0,t]$ is at most
\[
 \mathbb Q_z(\tau_{k-1}+1/n>t)+(1-p/4)^k .
\]
Indeed at each $\tau_i\le t-1/n$ where the paths have agreed so far,
the conditional chance of agreement through $\tau_i+1/n$ is at most
$1-p/4$ by the restart property and \eqref{eq:disagree}.
All previous tested intervals are in the stopped past, giving the
product bound by induction. Send $n$ and then $k$ to infinity.
Conditional agreement probability of two independent samples equals
the sum of the squares of the atom masses of their common law.
Thus the assertion on $P$ follows, taking a countable sequence
$t\downarrow0$ and using restriction of paths.

Finally the first solution visits a fixed closed disk contained in
$P$ almost surely from every start. Here are details giving uniformity.
Choose a continuous nonnegative function $\xi$ on the closure supported
in a small neighborhood of the center, positive there, whose boundary
support lies within that disk. The event
\[
                   \int_0^3 \xi(X_s)\dd L_s>0
\]
has positive probability from each start. Indeed at some deterministic
time in $(0,1)$ the point is interior with positive probability by zero
boundary occupation. From every interior point a Brownian tube of
positive probability leads to first contact in the smaller positive
patch within one time unit. To construct the tube, follow an interior
curve to a point vertically above that patch, then cross the graph
vertically within a box where $\xi>0$. Before first contact the motion
is translated Brownian motion. After this contact there is positive
regulator increase arbitrarily soon almost surely by the same cone
argument and the strong Markov property of the driver. The single
solution restart property used here follows from the first part of
the disintegration argument. The displayed event is open on continuous
paths with increasing regulators for the topology of uniform
convergence on $[0,3]$, by convergence of Stieltjes integrals.
Weak continuity in the start and compactness give a strictly positive
uniform lower probability. Iterating in intervals of length three
proves the visit assertion.

At this first visit, on the event of agreement so far, restart the
conditional product coupling. The probability of continued agreement
is zero by the patch result. Thus agreement for the entire path has
probability zero, proving nonatomicity for every start.
\end{proof}

Theorem~\ref{th:diffuse} excludes strong existence and gives common-filtration failure
of pathwise uniqueness everywhere in the constructed domains.
Together with Section~\ref{sec:up} it proves Theorems~\ref{th:main}
and \ref{th:power}.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the literature search, the construction of the examples, the development and checking of the proofs, and the text.
The author accepts full responsibility for all mathematical claims and proofs.
This preprint has not been peer reviewed.

\end{document}